\documentclass[11pt,letterpaper,onecolumn]{article}
\usepackage[letterpaper,hmargin=1.04in,vmargin=1.02in,includefoot,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{times}
\usepackage{newtxmath}
\usepackage{microtype,enumitem,booktabs}
\usepackage[pdfencoding=auto,psdextra,hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Nearly-Linear-Time Local PageRank via Batched Active-Set Expansion},pdfauthor={},
  pdfinfo={Contributors={Guanyu Cui, Zhewei Wei, Mingji Yang}},
  pdflang={en-US},bookmarksopen=true,bookmarksnumbered=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\setlist{leftmargin=*,topsep=3pt,itemsep=2pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\crefname{lemma}{Lemma}{Lemmas}
\crefname{appendix}{Appendix}{Appendices}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}
\newcommand{\T}{\mathsf T}
\newcommand{\Pj}{\mathsf P}
\newcommand{\La}{\mathcal M}
\newcommand{\tLa}{\widetilde{\mathcal M}}
\newcommand{\ct}{\mathbf c}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}
\newcommand{\Drop}{\mathcal D}
\newcommand{\soft}{\widetilde O}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\pagestyle{plain}
\pagenumbering{roman}
\begin{titlepage}
\pdfbookmark[0]{Nearly-Linear-Time Local PageRank via Batched Active-Set Expansion}{title}
\centering
{\LARGE\bfseries Nearly-Linear-Time Local PageRank\\[4pt]via Batched Active-Set Expansion\par}
\bigskip
{\large\textbf{Contributors}\quad Guanyu Cui, Zhewei Wei, Mingji Yang\par}
\bigskip
\begin{minipage}{0.94\textwidth}
\small
{\centering\large\bfseries Abstract\par}
\smallskip
\noindent
Given a seed in an unweighted undirected graph, a restart probability $\alpha\in(0,1)$, and an accuracy $\eps\in(0,1]$, we approximate the seed's personalized PageRank vector $\pi$ by a sparse vector $p$ satisfying $0\le\pi-p\le\eps d$, where $d$ is the degree vector. Our Las Vegas algorithm runs in $O((1/\eps)\log^{O(1)}(2/\eps))$ time both in expectation and with high probability, independently of $\alpha$ and the graph size. It returns an explicit Andersen--Chung--Lang residual certificate and uses $O(1/\eps)$ queries on every execution. For $\alpha=1/2$, we prove a matching lower bound of $\Omega(1/\eps)$ on the worst-case expected number of queries.

\medskip\noindent
Local push takes $O(1/(\eps\alpha))$ time. Cui, Wei, and Yang refined the active-set method of Wei and Yang to obtain a running time of $\min\{1/(\eps\sqrt{\alpha}),1/\eps^2\}\,\mathrm{polylog}(1/(\eps\alpha))$. They asked whether $(1/\eps)\,\mathrm{polylog}(1/(\eps\alpha))$ time is possible. Li, Xu, Yang, and Zhou obtained $(1/\eps)^{1+o(1)}$ expected work independent of $\alpha$, assuming that linear systems can be solved exactly in nearly linear work. Our bound includes the cost of approximate solves.

\medskip\noindent
The active-set method solves a restricted PageRank system and then expands the set by at most one hop. We show how to cross many hops in one batch. In an ideal process, we increase the source mass continuously and activate each vertex when its residual reaches a threshold. At every instant, the potential solves the restricted system on the current active set. Our algorithm approximates the flow to the boundary and makes one signed correction per batch. An exit-probability inequality shows that the correction reduces the excess residual by a constant factor. To bound the cost of reading sampled edges at vertices activated later, we combine distance doubling with an error bound that holds under adaptive activations.

\bigskip\noindent
\textbf{AI Disclosure and Status of This Work.}
This work is a continuation of our ongoing research on local PageRank computation, building on the active-set framework developed in~\cite{wy,cwy}. We obtained the results presented in this manuscript with substantial assistance from OpenAI Codex and GPT-6.3 Astra. AI contributed to the development and checking of the algorithm and proofs, including the continuous activation rule, signed correction, exit tests, distance-doubling argument, and analysis of adaptive sampling. The text of this manuscript was generated by GPT-6.3 Astra.

\medskip\noindent
We are making this preliminary version publicly available to document the current progress of our research. The proofs have not yet been fully verified or understood by the contributors. We are currently working on verifying, understanding, and simplifying the arguments, and preparing a self-contained and well-written version of the work.
\end{minipage}
\par\vspace{1.5em}
\begin{minipage}{0.94\textwidth}
\small
{\large\bfseries Contents\par}
\medskip
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.6em}}
\@starttoc{toc}
\makeatother
\end{minipage}
\end{titlepage}
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}
Can we compute local PageRank in nearly the time it takes to read the relevant adjacency lists? With cached adjacency lists, local push~\cite{acl} uses $O(1/\eps)$ queries but takes $O(1/(\eps\alpha))$ time. On a path, active-set methods~\cite{wy,cwy} may need a new solve for each edge. We batch these expansions to obtain $O((1/\eps)\log^{O(1)}(2/\eps))$ time, independently of the restart probability $\alpha$ and the graph size.

\lead{Problem and certificate}
Work on the connected component of the seed $s$ in a finite simple undirected unweighted graph, with adjacency matrix $A$, degree matrix $D$, degree vector $d$ and $\vol U=\sum_{i\in U}d_i$. For $f=e_s$ and $0<\alpha<1$, put
\[
 M_\alpha=D-(1-\alpha)A,\qquad \pr_\alpha(b)=\alpha DM_\alpha^{-1}b,\qquad \pi=\pr_\alpha(f).
\]
Thus $\pi$ is the endpoint distribution of a walk from $s$ that stops with probability $\alpha$ before each step. Extend vectors by zero off the component. For isolated $s$, take $\pr_\alpha$ to be the identity and return $(f,0)$. Following Andersen, Chung, and Lang~\cite{acl}, for $0<\eps\le1$ we seek explicit sparse vectors $p,r$ satisfying
\begin{equation}\label{eq:acl}
 p=\pr_\alpha(f-r)\ge0,\qquad 0\le r\le\eps d .
\end{equation}
Since $\pr_\alpha$ is nonnegative and fixes $d$, \eqref{eq:acl} implies $0\le\pi-p=\pr_\alpha(r)\le\eps d$. Moreover, \eqref{eq:acl} can be checked directly by a sparse matrix product on cached rows, and our algorithm checks it before returning.

\lead{Access model}
Degree and indexed-neighbor queries, vertex-label comparisons, real arithmetic and comparisons, local word operations and independent uniform draws on $[0,1]$ cost one each. No preprocessing or knowledge of graph size is needed. We account for approximate solves but do not bound bit complexity.

\begin{theorem}\label{thm:main}
For $0<\alpha<1$, $0<\eps\le1$, and any fixed $c>0$, a Las Vegas algorithm returns explicit sparse vectors $p,r$ satisfying~\eqref{eq:acl} and
\begin{equation}\label{eq:supp}
 \vol(\supp p)\le2/\eps,\qquad |\supp r|\le1+2/\eps .
\end{equation}
It uses $O(1/\eps)$ queries on every execution and runs in $O((1/\eps)\log^{O(1)}(2/\eps))$ time both in expectation and with probability at least $1-(\eps/2)^c$.
\end{theorem}

The query bound is tight even for the weaker entrywise error guarantee $|p-\pi|\le\eps d$.

\begin{theorem}\label{thm:lower}
For $\alpha=1/2$, any algorithm that returns an explicit $p$ with $|p-\pi|\le\eps d$ with probability at least $2/3$ on every input has worst-case expected query complexity $\Omega(1/\eps)$.
\end{theorem}

\lead{Comparison with previous work}
Wei and Yang~\cite{wy} alternate between solving on an active set and adding boundary vertices with large residuals. Cui, Wei, and Yang (CWY)~\cite[Theorem~1.2]{cwy} reduce the time to $\min\{1/(\eps\sqrt{\alpha}),1/\eps^2\}$ up to polylogarithms in $1/(\eps\alpha)$. They ask whether $(1/\eps)\,\mathrm{polylog}(1/(\eps\alpha))$ time is possible. \Cref{thm:main} achieves this with a polylogarithmic factor in $1/\eps$ alone.

Zhou~\cite[Corollary~23]{zhou} obtains the residual certificate~\eqref{eq:acl} deterministically by combining accelerated updates with a decreasing regularization parameter. The work is $1/(\eps\sqrt{\alpha})$ up to polylogarithms in $1/(\eps\alpha)$. Zhou's Las Vegas algorithm batches support expansions and uses certified linear solves to achieve the same bound in expectation. Our restart probability $\alpha$ corresponds to $\alpha/(2-\alpha)$ for Zhou's lazy walk.

Li, Xu, Yang, and Zhou~\cite[Theorem~1.2 and Section~2]{li} obtain~\eqref{eq:acl} in $(1/\eps)^{1+o(1)}$ expected work independent of $\alpha$, assuming nearly linear work for exact linear solves. Our bound includes approximate solves, holds in expectation and with high probability, and comes with $O(1/\eps)$ queries on every run.

\section{From one-hop expansion to batched activation}\label{sec:overview}
In the CWY algorithm, the source is fixed, and each solve tells us which boundary vertices to add next. We instead increase the source gradually and let the flow continue through a vertex as soon as it joins the active set. We first describe an ideal batch with exact exit rates.

\lead{The restricted equation}
Assume $d_s>0$, $\eps d_s<1$ and $\alpha\le1/2$; \cref{sec:alg} handles the other cases. Write $M=M_\gamma$ for $\gamma=\max\{\alpha,\eps^2/16\}$, so $1/\sqrt\gamma\le4/\eps$. On a set $U$ containing $s$, prescribe residual $q_i=\lambda d_i$. CWY's exact system~\cite[Eq.~(10)]{cwy} is
\[
 M_{UU}x_U=f_U-q_U,\qquad x_{\bar U}=0 .
\]
In their notation the degree-normalized reserve at restart probability $\gamma$ is $\gamma x$. Their Algorithm~1 uses $\lambda=\eps/2$. After an approximate solve it stops if all boundary residuals are at most $\eps d_i$; otherwise it adds every boundary vertex with residual above $(\lambda+\kappa_{\rm CWY})d_i$ for a small gap $\kappa_{\rm CWY}>0$.

\lead{Increase the source continuously}
We keep the equation but change how the set grows. Set $q=\tfrac34\eps d$ and start with $U(0)=\{s\}$ and $x(0)=0$. Give the seed just enough mass to reach $q_s$, then supply the rest at a constant rate:
\[
 b=(1-q_s)e_s,\qquad f(t)=q_s e_s+t b,\qquad 0\le t\le1 .
\]
How should $x$ change as the source grows? While $U=U(t)$ is fixed, differentiating the restricted equation with source $f(t)$ gives the rate $y=y(t)$ at which to increase $x$:
\[
 M_{UU}y_U=b_U,\qquad y_{\bar U}=0 .
\]
This has a simple walk interpretation. Inject walks at rate $b$ and follow each until it leaves $U$ or stops. The visit rates $d_i y_i$ solve the balance equations $d_i y_i=b_i+(1-\gamma)\sum_{j\in U:\,j\sim i}y_j$ on $U$. Thus $y\ge0$, and $b-My$ gives the first-exit rates at ordinary vertices. Stopped walks go to ground.

Start a counter at zero for each outside vertex $i$ and increase it at its exit rate. When the counter reaches $q_i$, activate $i$ and route subsequent flow through it. Activate all ties, including at $t=1$.

\lead{Why this is a restricted solve}
Write $x(t)=\int_0^t y(u)\,du$. The cumulative exits on ordinary vertices are $\ct(t)=t b-Mx(t)$, so
\[
 f(t)-Mx(t)=q_s e_s+\ct(t).
\]
The seed receives no exits. Every other active vertex $i$ received exactly $q_i$ before it opened and none afterwards. Outside $U$ no counter exceeds its threshold. Since the sets only grow, $x(t)$ vanishes off $U=U(t)$. Hence at every time, including activation times,
\[
 \boxed{M_{UU}x(t)_U=f(t)_U-q_U}\qquad\text{and}\qquad 0\le f(t)-Mx(t)\le q .
\]
At $t=1$ the final set satisfies the CWY equation with source $f$, restart probability $\gamma$ and threshold $\lambda=3\eps/4$, even though the sequence of sets can differ. Since $M$ has nonnegative column sums, $\sum_i(f-Mx(1))_i\le1$, so the ideal batch opens volume at most $4/(3\eps)$.

\lead{Two hops in one batch}
On the path $s$--$u$--$v$ take $\gamma=1/2$ and $\eps=1/12$. Then $q=(1,2,1)^\top/16$ and $b_s=15/16$. The exit rate at $u$ is $15/32$, so $u$ opens at time $4/15$. Now $y_s-y_u/2=15/16$ and $2y_u-y_s/2=0$. The exit rate at $v$ is $y_u/2=15/112$, so $v$ opens at time $4/15+7/15=11/15$. Both vertices open before the batch ends. But if we recompute $y$ from scratch each time, we still pay for a solve per activation.

\newpage
\lead{From exact to approximate rates}
Initialize $U=\varnothing$ and $x=0$ once. The set $U$ records which rows have been opened. A vertex can stay in $U$ even if its potential is zero. Each batch routes only the excess
\[
 r=f-Mx,\qquad b=(r-q)_+,\qquad B=\|b\|_1 .
\]
Stop when $B\le\eps/8$. Otherwise activate all $i$ with $r_i\ge q_i$. \emph{Grow} holds $x$ fixed and routes $b$ for one time unit. Each exterior counter starts at $r_i$ and grows at its approximate exit rate until it hits $q_i$. Write $\ct$ for the integrated exits, including ground. On rows $F$ opened during Grow, $\ct_i=q_i-r_i$. On older rows, $\ct_i=0$.

With exact rates, integration gives $y\ge0$ with $My=b-\ct$ on ordinary vertices, so $r-My=\min\{r,q\}+\ct\le q$. For approximate rates, the exit test below alone cannot bound the error after clipping the solution for $(b-\ct)_U$ by $B/3$ (\cref{sec:alg}). We reserve a quarter of the counts and make one signed correction on the enlarged set $U$.
\[
 M_{UU}y_U=(b-\tfrac34\ct)_U,\qquad x\gets x+(\widehat y-\delta\one)_+ .
\]
Here $\delta$ covers the error in $\widehat y$ on the original graph. Only the counts on $F$ enter the solve.

\lead{What replaces the exact equation}
Set $b_o=0$ at ground. For $S\subseteq U$ and $T$ outside $U$ (possibly including $o$), let $w_i$ be the probability that a walk from $i$ first exits $S$ into $T$. We require the \emph{exit test} (\cref{lem:test})
\[
 \ct\ge0,\qquad \|\ct\|_1=B,\qquad (b-\ct)^\top w\le B/64\quad\text{for all such }S,T .
\]
With exact rates $(b-\ct)^\top w\le0$ because any successful walk still succeeds from its first exit from the current active set. For approximate rates, \cref{sec:test} uses $\ct$ as extra stopping weights to derive~\eqref{eq:testexit} from~\eqref{eq:rate}. Its auxiliary matrices $Q_j$ appear only in the proof.

\Cref{sec:alg} uses the test twice. Taking $S=U$ bounds exterior excess. Excluding rows with $y_i<0$ bounds the cost of clipping. The new excess falls below $B/3$ and $\Phi=\sum_i\max\{r_i,q_i\one_U(i)\}$ rises by at most $B/3$. Thus $\tfrac34\eps\vol U\le\Phi\le1+\sum_{j\ge1}3^{-j}=3/2$, giving $\vol U\le2/\eps$. At termination $r\le7\eps d/8$. The variation of $x$ is at most $2/\eps$, so restoring $\alpha$ adds at most $(\gamma-\alpha)(2/\eps)d\le\eps d/8$ to the residual.

\lead{How Grow avoids a full solve per activation}
Grow solves on blocks of active rows in a binary schedule. Marked walks~\cite{dggp} replace paths through a block by sampled edges. Undoing a block preserves all activations. Even a degree-two vertex may have many sampled edges to read when it opens. Within each group a vertex pays again only if its distance to unopened rows more than doubles. We estimate distances using~\cite{fng} and bound errors uniformly since samples influence later activations (\cref{sec:roadmap,tab:roadmap}).

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}lll@{}}
\toprule
Question & Main argument & Where \\
\midrule
Why does each batch shrink the excess? & Signed correction and potential $\Phi$ & \Cref{sec:alg} \\
Why do approximate rates suffice? & One comparison chain & \Cref{sec:test} \\
How much work does Grow take? & Local work and later reads & \Cref{sec:roadmap} \\
\midrule
How are the rates maintained? & Binary schedule and marked walks & \Cref{app:time} \\
Which old records can be read? & Distance doubling and released energy & \Cref{app:price} \\
What if the next row depends on the sample? & Predictable tests at increasing precision & \Cref{app:adaptive} \\
\bottomrule
\end{tabular}
\caption{Where the proof of \cref{thm:main} uses each ingredient.}\label{tab:roadmap}
\end{table}

\clearpage
\section{Batch activation}\label{sec:alg}
Assume the seed is nonisolated ($d_s>0$). If $\eps d_s\ge1$, return $(p,r)=(0,f)$, which immediately satisfies~\eqref{eq:acl} and~\eqref{eq:supp}. Otherwise fix the shifted restart probability, matrix and vector threshold
\[
 \gamma=\max(\alpha,\eps^2/16),\qquad M=M_\gamma=D-(1-\gamma)A,\qquad q=\tfrac34\eps d .
\]
If $\alpha>1/2$, run the local push at the end of this section. Otherwise model stopping with probability $\gamma$ by a step to ground $o$. Include $o$ in exit distributions and omit it in products with $M$ and in residuals. Query each degree on first sight and cache each row on activation.

For the precision parameters, set $h=\lceil\log_2(64/\eps)\rceil$, $\ell=C_0h$ for a sufficiently large integer $C_0$ depending only on $c$, $N=2^\ell$, $\delta=N^{-10}$ and $\omega=N^{-40}$. Let $\soft{}$ hide powers of $\log(2/\eps)$ only.

\medskip
\noindent\fbox{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{%
\textbf{Batch activation.} Start with $U=\varnothing$, $x=0$. Repeat with $r=f-Mx$, $b=(r-q)_+$ and $B=\|b\|_1$.
\begin{enumerate}
\item If $B\le\eps/8$, restore $\alpha$ and verify~\eqref{eq:acl}--\eqref{eq:supp} to finish. Otherwise activate all $i$ with $r_i\ge q_i$.
\item \textbf{Grow.} Hold $x$ fixed. For one time unit, increase exterior counters from $r_i$ at the approximate first-exit rates of $b$ from the current $U$ (\cref{sec:test,app:time}). Activate each $i$ as its counter hits $q_i$, including ties at the end. Let $F$ contain just the vertices activated in this step.
\item \textbf{Correct.} On the enlarged set $U$, compute $\widehat y$ supported on $U$ with $\|\widehat y-y\|_\infty\le\omega$ for the system
\[
 M_{UU}y_U=b_U-\tfrac34\big(\one_F\cdot(q-r)\big)_U,
\]
and update $x\gets x+(\widehat y-\delta\one)_+$.
\end{enumerate}}}
\medskip

Activation adds a vertex to $U$. We keep $U$ and $x$ across batches and reset the counters. Step~3 uses the batch's initial $r$ in the entrywise product $\one_F\cdot(q-r)$. Extend $y$ by zero off $U$.

\lead{What Grow must guarantee}
Let $\ct$ count the integrated exits, including mass $\ct_o$ at ground. Since $\ct_i=q_i-r_i$ on $F$ and $\ct_i=0$ on older rows, Step~3 solves $M_{UU}y_U=(b-\tfrac34\ct)_U$.

Track $\Phi=\sum_i\max\{r_i,q_i\one_U(i)\}$ over ordinary vertices. Fix $S\subseteq U$ and $T$ outside the final $U$, possibly including $o$. Let $w_i$ be the probability of first exiting $S$ into $T$ from $i$, with $w=\one_T$ off $S$. A successful walk from $b$ leaves the current active set by the time it hits $T$ and still succeeds from that exit. With exact rates, the Markov property and integration give $b^\top w\le\ct^\top w$. We need the following relaxation.

\begin{lemma}[Exit test]\label{lem:test}
Suppose a batch enters Grow with $\eps/8<B\le1$, $r\ge0$, $\supp b\subseteq U$ and $\Phi\le3/2$. Then with probability at least $1-(\eps/2)^{c+3}$, Grow keeps $\vol U\le2/\eps$ throughout, runs in $\soft(1/\eps)$ time, and produces integrated rates $\ct$ satisfying, simultaneously for all $S\subseteq U$ and $T\subseteq\bar U$ (possibly including $o$),
\begin{equation}\label{eq:testexit}
 \ct\ge0,\qquad \|\ct\|_1=B,\qquad (b-\ct)^\top w\le B/64,
\end{equation}
where we set $b_o=0$.
\end{lemma}

\lead{Why reserve a quarter}
On a single edge with both endpoints active, take $b=e_1$, $\ct=e_2$ and $\gamma\le1/64$. The only nonempty target is $\{o\}$. The largest discrepancy in~\eqref{eq:testexit} is $\gamma$, attained at $S=\{1\}$. Solving $My=b-\ct$ gives $y=(1,-1)^\top/(2-\gamma)$, so $\|(b-My_+-\ct)_+\|_1=(1-\gamma)/(2-\gamma)>B/3$. Thus~\eqref{eq:testexit} alone cannot bound this error by $B/3$ under full subtraction. We do not assume Grow produces these counts.

\newpage
\lead{Contraction}
To see the tradeoff, reserve a fraction $0<\eta<1$ and solve $M_{UU}y_U=(b-(1-\eta)\ct)_U$. Step~3 takes $\eta=1/4$. Put $u=(\widehat y-\delta\one)_+$ and $y_-=(-y)_+$. We will prove $b-Mu\ge0$ and bound the next excess $b'=(r-Mu-q)_+$ by $e=(b-Mu-\ct)_+$. Since $y_+=y+y_-$,
\[
 b-Mu-\ct=(b-My-\ct)-My_-+M(y_+-u).
\]
We bound the positive part of each term.
\begin{enumerate}
\item \emph{Exact signed solve.} On $U$, $(b-My-\ct)_U=-\eta\ct_U\le0$. Take $S=U$ and $T=\{i\notin U\cup\{o\}:(b-My)_i>\ct_i\}$. Then $w_o=0$ and $(Mw)_U=0$. Since $y$ vanishes outside $U$, $y^\top Mw=0$, giving
\[
 \|(b-My-\ct)_+\|_1=(b-\ct)^\top w+\eta\sum_{i\in U}\ct_iw_i\le (1/64+\eta)B .
\]
\item \emph{Clipping negative entries.} Let $U_-=\{i\in U:y_i<0\}$ and let $\phi_i$ be the probability of hitting $U_-$ before leaving $U$ or stopping. Then $\one-\phi$ is the exit test for $S=U\setminus U_-$ and $T=\bar U$ including $o$. Equal masses in~\eqref{eq:testexit} give $(\ct-b)^\top\phi\le B/64$. Since $M\phi$ vanishes on $U\setminus U_-$ and is nonnegative on $U_-$, we have $(b-(1-\eta)\ct)^\top\phi=y^\top M\phi\le0$. Thus
\[
 \eta\sum_{i\in U_-}\ct_i\le\eta\ct^\top\phi=(\ct-b)^\top\phi+y^\top M\phi\le B/64 .
\]
Off $U_-$, $My_-\le0$. On $U_-$, $y_+=0$, so $My_+\le0$ there and $My_-=My_+-My\le (1-\eta)\ct-b$. As $\one^\top My_-=\gamma d^\top y_-\ge0$,
\[
 \|(-My_-)_+\|_1\le\|(My_-)_+\|_1\le(1-\eta)\sum_{i\in U_-}\ct_i\le\frac{1-\eta}{64\eta}B .
\]
\item \emph{Solve error and nonnegativity.} Since $\|\widehat y-y\|_\infty\le\omega$, we have $\|u-y_+\|_\infty\le\delta+\omega$. Thus $\|M(y_+-u)\|_1\le2(\delta+\omega)\vol U\le B/64$.

Where $u_i=0$, $(b-Mu)_i\ge0$ by the off-diagonal signs. Where $u_i>0$, $y_i-u_i\ge\delta-\omega$ and $y_j-u_j\le\delta+\omega$ for all $j$, including those with $\widehat y_j\le\delta$. Hence $(b-Mu)_i=(1-\eta)\ct_i+(M(y-u))_i\ge(\gamma\delta-2\omega)d_i\ge0$.
\end{enumerate}
A larger reserve raises the boundary bound and lowers the clipping bound. Combining all three terms,
\[
 \frac{\|e\|_1}{B}\le \eta+\frac1{64}+\frac{1-\eta}{64\eta}+\frac1{64}
 =\eta+\frac1{64\eta}+\frac1{64}
 .
\]
Taking $\eta=1/4$ gives $\|e\|_1/B\le 21/64<1/3$.

\lead{Volume and residual}
At each batch start $r\ge0$ by induction, so $B\le\|r\|_1\le1$. Step~1 opens only rows with $r_i\ge q_i$, preserving $\Phi$ and ensuring $\supp b\subseteq U$. Set $\bar r=q$ on $U$ after Step~1 and $\bar r=r$ elsewhere. Then $\Phi=\|\bar r\|_1+B$.

At time $t$ during Grow, $\bar r$ plus the accumulated exits has mass $\|\bar r\|_1+tB\le\Phi$ including ground. Its entries equal $q_i$ on active vertices and are at most $q_i$ on other ordinary vertices, even at a crossing before we read the row. Thus $\tfrac34\eps\vol U\le\Phi$ throughout Grow.

At the end of the batch, $r-b\le\bar r$ and $0\le b-Mu\le\ct+e$, so the updated residual $r'=r-Mu=(r-b)+(b-Mu)$ satisfies
\[
 0\le r'\le\bar r+\ct+e,\qquad b'=(r'-q)_+\le e,\qquad \Phi'\le\Phi+\|e\|_1 .
\]
Indeed $\bar r+\ct$ equals $q$ on the enlarged $U$ and is at most $q$ elsewhere on ordinary vertices. Thus $\max\{r'_i,q_i\one_U(i)\}\le\bar r_i+\ct_i+e_i$. Summing proves the last bound, and $B'=\|b'\|_1\le\|e\|_1<B/3$.

\lead{The two factors of $3/4$}
The correction subtracts $3/4$ of the exit counts to control clipping. The threshold $q=\tfrac34\eps d$ determines how much volume we can open. From $\Phi_0=1$ and $B_0\le1$ we get $\Phi\le1+\sum_{j\ge1}3^{-j}=3/2$, so $\vol U\le(3/2)/(\tfrac34\eps)=2/\eps$. This verifies the hypotheses of \cref{lem:test} inductively. After $O(h)$ batches, $B\le\eps/8$ gives $0\le f-Mx\le q+(\eps/8)\one\le7\eps d/8$.

\lead{Restoring $\alpha$}
Let $x_{\min}$ be the component minimum. It is zero if $\supp x$ is empty or has an outgoing edge. Otherwise the cached rows cover the component and give the minimum directly. Summing $Mx\le f$ over $\{i:x_i\ge\lambda\}$, internal edges contribute nonnegative mass and each crossing edge $ij$ contributes $x_i-(1-\gamma)x_j\ge x_i-x_j$ for $x_i\ge\lambda>x_j$. Thus no edge drops by more than one. From a positive vertex follow a simple path to a minimum, stopping at the first zero if one occurs. All vertices before the last lie in $\supp x$, so the path has at most $|\supp x|\le2/\eps$ edges. Hence $x-x_{\min}\one\le(2/\eps)\one$. Set
\[
 p=D\big(\alpha x+(\gamma-\alpha)x_{\min}\one\big),\qquad
 r=f-Mx+(\gamma-\alpha)A(x-x_{\min}\one)=f-M_\alpha D^{-1}p/\alpha .
\]
The added residual lies between $0$ and $(\eps^2/16)\,(2/\eps)d=\eps d/8$, giving $0\le r\le\eps d$. As $\supp p\subseteq U$, we have $\vol(\supp p)\le2/\eps$. Every positive coordinate $i\ne s$ of $x$ has a neighbor in $\supp x$, since otherwise $(Mx)_i=d_i x_i>f_i$. Thus $\supp r$ lies in the union of $\{s\}$ and the neighbors of $\supp x$, giving $|\supp r|\le1+\vol(\supp x)\le1+2/\eps$. We verify~\eqref{eq:acl} and~\eqref{eq:supp} from cached rows before accepting.

\lead{Solves, fallback, and proof of \cref{thm:main}}
To solve $Sy=a$ on active rows we invoke approximate SDD solves~\cite[Theorem~2.1]{cwy} (based on~\cite{st,js}), whose work is linear in the explicit size up to polylogarithms in dimension, inverse relative energy tolerance and inverse failure probability. Every solved row retains at least one physical ground link of weight $\gamma\ge\eps^2/16$, so $S\succeq\gamma I$ (unopened vertices and their arbitrarily large degrees never enter $S$). Hence $\norm yS=(y^\top Sy)^{1/2}\le\|a\|_2/\sqrt\gamma$ and any error vector $e'$ satisfies $\|e'\|_\infty\le\norm{e'}S/\sqrt\gamma$. On success every right-hand side has $\|a\|_2\le2$, so relative energy tolerance $\gamma\omega/2$ guarantees $\|e'\|_\infty\le\omega$.

We cap the fast procedure at $\soft(1/\eps)$ work, enforce $\vol U\le2/\eps$ before opening any row, and query only $s$ and labels seen in opened rows, aborting on any violation. On failure or timeout, or when $\alpha>1/2$, we run local push. Start at $x=0$. While $r'_i=(f-Mx)_i>3\eps d_i/4$, increase $x_i$ by $r'_i/d_i-\eps/2$. Each pushed row retains residual at least $\eps d_i/2$, so pushed rows have total volume at most $2/\eps$. Each push removes more than $\gamma\eps d_i/4$ mass. With a queue and balanced dictionaries the push takes $O(1/\eps)$ additional queries and $O(\log(2/\eps)/(\eps\gamma))$ time. Finish by restoring $\alpha$ as above.

\begin{proof}[Proof of \cref{thm:main} given \cref{lem:test}]
The volume cap and the push bound give $O(1/\eps)$ queries on every execution. For $\alpha>1/2$, local push takes $O((1/\eps)\log(2/\eps))$ time. Otherwise each of $O(h)$ batches adds one $\soft(1/\eps)$ correction to Grow. By Appendix~\ref{app:prob}, the probability of any failure across all batches and correction solves is at most $(\eps/2)^{c+3}$. Since $1/(\eps\gamma)\le16/\eps^3$, fallback adds $O(1)$ expected time and occurs with probability at most $(\eps/2)^c$. Verification ensures~\eqref{eq:acl} and~\eqref{eq:supp} on every execution.
\end{proof}

\begin{proof}[Proof of \cref{thm:lower}]
It suffices to consider $\eps\le1/16$. Attach $m=\lfloor 1/(16\eps)\rfloor$ two-edge paths to $s$ and order its neighbors by path. On each path, an independent fair bit assigns a known label pair to its inner and outer vertices. The PageRank equation gives masses $1/(3m)$ and $1/(12m)$ respectively. Their gap $1/(4m)>3\eps$ ensures that even $|p-\pi|\le\eps d$ identifies all $m$ bits. Each query reveals at most one bit. Given the algorithm's coins and any transcript missing a bit, its success probability is at most $1/2$. Average success at least $2/3$ thus requires learning all bits with probability at least $1/3$, giving worst-case expected query complexity at least $m/3=\Omega(1/\eps)$.
\end{proof}

\section{Proving the exit test}\label{sec:test}
Fix a test $(S,T)$ in \cref{lem:test}. We compare the success mass $b^\top w$ at the input with $\ct^\top w$ at the exits. The test fixes $S$ while Grow changes its active set. We approximate $w$ by a sum of nonnegative differences, compare each with one segment of Grow and average over starting segments.

Use all physical edges incident to the final active set $U$ of this batch. Give each edge weight $1-\gamma$ and each incidence a link of weight $\gamma$ to ground $o$. The Laplacian $\La$ includes $o$, so $\La\one=0$. With $o$ fixed at zero, $\La$ agrees with $M$ on $U$ since unseen edges miss all active rows.

For a symmetric matrix $Q$ that is positive definite on a set of ordinary rows $V$, define the \emph{transfer} $\T_V^Q$ and its transpose, the \emph{harmonic extension} $\Pj_V^Q$, by
\[
 \T_V^Q a=a-Qy,\quad y_V=Q_{VV}^{-1}a_V,\quad y_{\bar V}=0;
 \qquad (\Pj_V^Q g)_{\bar V}=g_{\bar V},\quad (Q\Pj_V^Q g)_V=0 .
\]
The extension minimizes $Q$-energy given the exterior values. For $Q=\La$, $\T_V^\La a$ gives first exits from $V$, including exits to $o$, and $y_i\La_{ii}$ counts visits to $i$. Extra diagonal weights kill walks at the corresponding rates. These transfers preserve nonnegativity, never increase mass and compose under nested elimination.

\lead{Segments and the rate condition}
Split Grow into $J=128L$ equal segments, $L=8h+1$. Let $U_t$ be the active set at the start of segment $t$ ($0\le t<J$), with $U_J=U$. Between activations the current set $U'$ and approximate rates $\widehat r$ are constant, with $U_t\subseteq U'\subseteq U_{t+1}$. Let $R_t$ be the average of $\widehat r$ over segment $t$. Then $\ct=J^{-1}\sum_{t=0}^{J-1}R_t$ and $R_t\le J\ct$.

Set $\xi=1/(10^4L)$ and $\nu=N^{-25}$. For each constant-rate subinterval of segment $t$, \cref{app:time} gives a symmetric $\tLa=\La+E$ that may depend on the subinterval and satisfies
\begin{equation}\label{eq:rate}
\begin{aligned}
 &-\xi\La\preceq E\preceq\xi\La,\qquad E_{U_t,:}=0,\qquad \Pj_{U'}^{\tLa}\ge0,\\
 &\widehat r\ge0,\qquad \widehat r_{U'}=0,\qquad \|\widehat r\|_1=B,\qquad
 \|\widehat r-\T_{U'}^{\tLa}b\|_1\le\nu .
\end{aligned}
\end{equation}
The zero rows $E_{U_t,:}=0$ prevent errors from accumulating across earlier stages of the comparison.

\lead{One comparison chain}
The auxiliary chain visits growing subsets of $S$, halving the conductance scale $\sigma_j$ while keeping the stopping weights $\ct$ fixed.
\[
 W=\diag(\ct),\qquad \sigma_j=2^{4h-j},\qquad Q_j=W+\sigma_j\La\qquad(0\le j<L).
\]
Fix a starting segment $0\le i\le J-L$. Set $a_0=b$ and for $0\le j<L$ put
\[
 t=i+j,\qquad V_j=S\cap U_{t+1},\qquad a_{j+1}=\T_{V_j}^{Q_j}a_j=a_j-Q_jy_j,\qquad
 \cE_j=a_j^\top y_j=\norm{y_j}{Q_j}^2 .
\]
Stage $j$ uses segment $i+j$ (\cref{fig:chain}). Earlier stages acted inside $U_t$, where $E$ vanishes. Since $\one^\top\La=0$, stage $j$ absorbs $\one^\top Q_jy_j=\ct^\top y_j$, summing to at most $B$. The identity $Q_j=2Q_{j+1}-W$ for $j<L-1$ bounds the energy of the test differences by the same counts.

\begin{figure}[t]
\centering
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{0.72\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
 & \multicolumn{4}{c}{Segment $t$ used by the comparison chain}\\
\cmidrule(l){2-5}
Start $i$ & $Q_0$ & $Q_1$ & $Q_j$ & $Q_{L-1}$\\
\midrule
$0$   & $0$ & $1$ & $j$ & $L-1$\\
$1$   & $1$ & $2$ & $1+j$ & $L$\\
$2$   & $2$ & $3$ & $2+j$ & $L+1$\\
$J-L$ & $J-L$ & $J-L+1$ & $J-L+j$ & $J-1$\\
\bottomrule
\end{tabular*}
\caption{Stage $j$ uses $Q_j$ on $V_j=S\cap U_{t+1}$ in segment $t=i+j$. For fixed $j$, the map $i\mapsto i+j$ is injective, so averaging over starts charges each $R_t$ at most once for the $j$th test difference.}\label{fig:chain}
\end{figure}

\begin{lemma}[Single-stage comparison and energy bound]\label{lem:one}
Assume~\eqref{eq:rate} holds on every subinterval and $\vol U\le2/\eps$. For any start $0\le i\le J-L$ and every $0\le j<L$:
\begin{enumerate}[label=(\alph*)]
\item For every $g\ge0$ that vanishes on $U\setminus S$ and satisfies $Q_jg\ge0$ on $V_j$,
\begin{equation}\label{eq:compare}
 a_{j+1}^\top g\le R_{i+j}^\top g+2\xi\sqrt{\cE_j}\,\norm g{Q_j}+\nu\|g\|_\infty .
\end{equation}
\item The stage energies satisfy $\cE_j\le3JB$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (a).} Fix a constant-rate subinterval of segment $t=i+j$ with active set $U'$ ($U_t\subseteq U'\subseteq U_{t+1}$), and write $Q=Q_j$. Set $V'=U'\cap S\subseteq V_j$, and transfer $a_j$ through $V'$ in $Q$ with potential $\widetilde y$ (so $\widetilde y_{V'}=Q_{V'V'}^{-1}(a_j)_{V'}$ and $\widetilde y_{\bar V'}=0$). Because $V'\subseteq V_j$ and $Q$ has nonpositive off-diagonals and nonnegative inverses, $0\le\widetilde y\le y_j$, whence $\norm{\widetilde y}Q^2=a_j^\top\widetilde y\le\cE_j$.

Put $g'=\Pj_{U'}^{\tLa}g$. We bound $a_{j+1}^\top g$ in two steps. First, $a_{j+1}=a_j-Q\widetilde y-Q(y_j-\widetilde y)$, and $(y_j-\widetilde y)^\top Qg\ge0$ since $y_j-\widetilde y\ge0$ is supported on $V_j$ where $Qg\ge0$; thus $a_{j+1}^\top g\le(a_j-Q\widetilde y)^\top g$. Next, $a_j-Q\widetilde y\ge0$ vanishes on $V'$; outside $U'$ we have $g'=g$; and on $U'\setminus V'\subseteq U\setminus S$ we have $g=0\le g'$ by~\eqref{eq:rate}. Therefore $(a_j-Q\widetilde y)^\top g\le(a_j-Q\widetilde y)^\top g'$.

Second, because $E_{U_t,:}=0$ and $(\tLa g')_{U'}=0$ with $U_t\subseteq U'$, we have $(\La g')_{U_t}=0$. Every earlier stage $l<j$ subtracted $Q_ly_l$ with $\supp y_l\subseteq U_t$, so $y_l^\top Q_lg'=y_l^\top Wg'\ge0$ and hence $a_j^\top g'\le b^\top g'$. Moreover, $\supp\widetilde y\subseteq V'\subseteq U'$, where $(\La g')_{U'}=-(Eg')_{U'}$, so $-(Q\widetilde y)^\top g'=-\widetilde y^\top Wg'+\sigma_j\widetilde y^\top Eg'$. Combining both steps gives
\[
 a_{j+1}^\top g\le(a_j-Q\widetilde y)^\top g'\le b^\top g'-\widetilde y^\top Wg'+\sigma_j\widetilde y^\top Eg' .
\]
Drop $-\widetilde y^\top Wg'\le0$. Energy minimization in $\tLa$ and $(1-\xi)\La\preceq\tLa\preceq(1+\xi)\La$ give $\norm{g'}\La\le\sqrt{(1+\xi)/(1-\xi)}\,\norm g\La\le2\norm g\La$, so
\[
 \sigma_j\widetilde y^\top Eg'\le\xi\sigma_j\norm{\widetilde y}\La\norm{g'}\La\le2\xi\norm{\widetilde y}Q\norm gQ\le2\xi\sqrt{\cE_j}\,\norm gQ .
\]
Finally, $b^\top g'=(\T_{U'}^{\tLa}b)^\top g\le\widehat r^\top g+\nu\|g\|_\infty$ by~\eqref{eq:rate}. Averaging over time in segment $t$ proves~\eqref{eq:compare}.

\emph{Part (b).} Choose $j$ maximizing $\cE_j$. At $j=0$, since $Q_0\succeq\sigma_0\La$, $b_o=0$ and $\gamma\sigma_0\ge\eps^2\cdot 2^{4h}/16\gg1$, we have $\cE_0\le B^2/(\gamma\sigma_0)\le B$. For $j>0$, set $Q'=Q_{j-1}=2Q_j-W$ and $\bar y=\Pj_{V_{j-1}}^{Q'}y_j$. Since $a_j$ vanishes on $V_{j-1}\subseteq V_j$, we have $(Q_jy_j)_{V_{j-1}}=0$, hence $(Q'(\bar y-y_j))_{V_{j-1}}=(Wy_j)_{V_{j-1}}\ge0$. Inverse positivity gives $\bar y\ge y_j$, and summing rows of $V_{j-1}$ (whose principal column sums are at least $\ct_u$) gives $\ct^\top(\bar y-y_j)\le\ct^\top y_j\le B$, so $\ct^\top\bar y\le2B$. By energy minimization, $\norm{\bar y}{Q'}^2\le\norm{y_j}{Q'}^2\le2\cE_j$. By the maximum principle and $(Q_j)_{V_jV_j}\ge\sigma_jM_{V_jV_j}$, we have $\|\bar y\|_\infty\le\|y_j\|_\infty\le B/(\gamma\sigma_j)$.

Notice that $\bar y\ge0$ vanishes on $U\setminus S$ (since $\supp y_j\subseteq V_j\subseteq S$) and satisfies $(Q'\bar y)_{V_{j-1}}=0$. Applying part~(a) at stage $j-1$ with $g=\bar y$, using $R_{i+j-1}\le J\ct$ and $\cE_{j-1}\le\cE_j$, yields
\[
 \cE_j=a_j^\top y_j\le a_j^\top\bar y\le J\ct^\top\bar y+2\sqrt2\,\xi\cE_j+\nu B/(\gamma\sigma_j).
\]
Since $J\ct^\top\bar y\le2JB$, $2\sqrt2\,\xi<1/100$ and $\nu/(\gamma\sigma_{L-1})\le N^{-25}\cdot 2^{6h}\ll1$, rearranging gives $\cE_j\le3JB$.
\end{proof}

\newpage
\lead{Charging each exit once}
We now prove~\eqref{eq:testexit}. The same test differences will work for every starting segment, so we can average the comparisons in \cref{lem:one}. For the fixed $S,T$, let
\[
 w=\Pj_S^\La\one_T,\qquad w_j=\Pj_S^{Q_j}\one_T,\qquad w_L=0,\qquad
 g_j=w_j-w_{j+1}\quad(0\le j<L).
\]

\lead{Energy of the differences}
For $j<L-1$, the boundary values of $w_j$ and $w_{j+1}$ agree, so $g_j$ vanishes off $S$. On $S$ the identity $Q_j=2Q_{j+1}-W$ gives $Q_jg_j=Ww_{j+1}\ge0$. Hence $g_j\ge0$ and $\norm{g_j}{Q_j}^2=g_j^\top Ww_{j+1}\le\ct^\top g_j$ since $0\le w_{j+1}\le\one$.

The last difference $g_{L-1}=w_{L-1}$ has boundary values $\one_T$. It is nonnegative, vanishes on $U\setminus S$ and is $Q_{L-1}$-harmonic on $S$. Energy minimization gives
\[
 \norm{g_{L-1}}{Q_{L-1}}^2\le\one_T^\top W\one_T+\sigma_{L-1}\one_T^\top\La\one_T
 \le\ct^\top g_{L-1}+4\sigma_{L-1}/\eps,
\]
because $g_{L-1}=\one_T$ off $S$ and the seen graph has at most $\vol U\le2/\eps$ physical edges, each contributing weight $(1-\gamma)+2\gamma\le2$ to $\La$. Now $w-w_0$ vanishes off $S$ and satisfies $\La(w-w_0)=\sigma_0^{-1}Ww_0\ge0$ on $S$. Inverse positivity and row sums give $0\le w-w_0\le B\one/(\gamma\sigma_0)$. Thus, using $\ct^\top w_0\le B$ and $4\sigma_{L-1}/\eps=(4/\eps)\cdot2^{-4h}\le B$, we have
\[
 \sum_{j=0}^{L-1}g_j=w_0\le w,\qquad \sum_{j=0}^{L-1}\norm{g_j}{Q_j}^2\le B+4\sigma_{L-1}/\eps\le2B .
\]

\lead{Averaging over starts}
For any start $0\le i\le J-L$, harmonicity of $w_j$ on $S\supseteq V_j$ gives $a_{j+1}^\top w_j=a_j^\top w_j$. Telescoping, applying \cref{lem:one} to each $g_j$ with $\|g_j\|_\infty\le1$, and using Cauchy--Schwarz gives
\[
 b^\top w_0=\sum_{j=0}^{L-1}a_{j+1}^\top g_j
 \le\sum_{j=0}^{L-1}R_{i+j}^\top g_j+2\xi\sqrt{6JL}\,B+L\nu .
\]
Because the vectors $g_j$ do not depend on the start $i$, averaging over all $J-L+1$ starts charges each $R_t$ at most once for each $g_j$:
\[
 \frac1{J-L+1}\sum_{i=0}^{J-L}\sum_{j=0}^{L-1}R_{i+j}^\top g_j
 \le\frac{J}{J-L+1}\ct^\top\sum_{j=0}^{L-1}g_j
 \le\ct^\top w+\frac{B}{127},
\]
since $J=128L$ and $\ct^\top w\le B$. Finally $b^\top(w-w_0)\le B^2/(\gamma\sigma_0)$. Substituting $\xi=1/(10^4 L)$, $\nu=2^{-25C_0h}$, $\eps/8<B\le1$, $\gamma\ge\eps^2/16$ and $\sigma_0=2^{4h}\ge (64/\eps)^4$ gives
\[
\begin{aligned}
 \frac{(b-\ct)^\top w}{B}
 &\le\frac1{127}+2\xi\sqrt{6JL}+\frac{L\nu}{B}+\frac{B}{\gamma\sigma_0}\\
 &\le\frac1{127}+0.0056+\frac{8L}{\eps}\,2^{-25C_0h}+\frac{16\eps^2}{64^4}<\frac1{64}.
\end{aligned}
\]
This proves~\eqref{eq:testexit} for every $0<\eps\le1$ and all $S,T$ on the single event~\eqref{eq:rate}.

\clearpage
\section{The running time of Grow}\label{sec:roadmap}
\Cref{sec:test} proves the exit inequality once the rates satisfy~\eqref{eq:rate}. To maintain these rates, we use a binary tree for each segment. Put the initially active rows at the first leaf and the subsequent activations at successive leaves. At the midpoint of each internal node, restore its entry network, keep all newly discovered physical edges, and eliminate the rows opened in the left half. This \emph{rebuild} supplies the network for the right half.

\lead{One rebuild}
Set $D_*=2^{\lfloor\log_2(1/\sqrt\gamma)\rfloor}$, $\rho=\ell^{24}$ and $\zeta=\ell^{-4}$. The price of a record is its weight times the current seen distance capped at $D_*$. Its \emph{birth price} uses the distance at creation. Let $\Pi_{\rm read}$ sum the birth prices of old sampled records inspected in a segment, counting each inspection, even if the record is discarded because its other endpoint has been eliminated.

\begin{lemma}[Rate maintenance and local work, \cref{app:time}]\label{lem:time}
Suppose $\vol U\le2/\eps$ throughout Grow, the solves and walk lengths meet their stated bounds, and each elimination step satisfies the spectral and price bounds of \cref{lem:step}. Then the rates satisfy~\eqref{eq:rate}. Each sampled record has birth price in $[1/(\rho\kappa),1/\rho]$, where $\kappa$ is the polylogarithmic stretch of~\cite{fng}, and its price never increases. Grow takes $\soft(1/\eps)$ time plus $\soft(1)$ times the sum of $\Pi_{\rm read}$ over its segments.
\end{lemma}

\lead{All later reads}
Consider a record created at a midpoint. Its list is live only in the right half. If neither endpoint opens there, no later rebuild will inspect it. This observation lets us charge old reads at creation, even though the right half depends on the sample.

\begin{lemma}[Adaptive reads, \cref{app:price,app:adaptive}]\label{lem:reads}
In one segment of the binary schedule of \cref{app:time}, fix any rule that opens rows using only past draws. Each row opens at most once and reveals all its incident edges. Assume the seen graph stays connected and $\vol U\le2/\eps$. Except on an event of probability at most $N^{-4}$, the local spectral bounds imply $\Pi_{\rm read}=O(\ell^{10}/\eps)$.
\end{lemma}

By the minimum birth price in \cref{lem:time}, the bound in \cref{lem:reads} gives
\[
  \#\{\text{inspections of old records in a segment}\}
                 \le \rho\kappa\,\Pi_{\rm read}=\soft(1/\eps).
\]

\lead{Why the bound holds}
Group steps by tree depth and by their index within a rebuild. Let $S_k$ be the rows surviving step $k$ in a group, and $Z_k$ those still unopened at the end of its node. Rollback never undoes an activation, so $S_k\supseteq Z_k\supseteq S_{k+1}$. Write $D_A$ for distance to $A$ in the fixed input graph, capped at $D_*$. The function
\[
                   (D_{Z_k}-2D_{S_k})_+
\]
equals $D_{Z_k}$ on $S_k$. Elsewhere it is positive only if the distance more than doubles. For example, along a sequence of distances $0,1,2,5,6$, only $0\to1$ and $2\to5$ incur a charge. Each vertex thus pays $O(\ell)$ times per group. \Cref{app:price} translates this count into an energy bound. \Cref{app:adaptive} controls the sampling error uniformly over the tests used in that argument. The proof may choose the tests after the run; the algorithm must choose the next row from the past.

\begin{proof}[Completion of the proof of \cref{lem:test}]
First omit the work cutoff. On local success the mass argument in \cref{sec:alg} keeps $\vol U\le2/\eps$ even at a proposed activation. Given the history before each segment, apply \cref{lem:reads} to its activation rule, then average over that history. With \cref{lem:time}, all $J=O(h)$ segments together take $\soft(1/\eps)$ time and satisfy~\eqref{eq:rate}, so \cref{sec:test} gives~\eqref{eq:testexit}. By Appendix~\ref{app:prob}, failure has probability at most $(\eps/2)^{c+3}$. Reinstating the cutoff preserves successful runs.
\end{proof}

\clearpage
\appendix
\section{Maintaining the exit rates}\label[appendix]{app:time}
We prove \cref{lem:time} by maintaining~\eqref{eq:rate} and accounting for the work of each rebuild.

\subsection{The seen graph and the binary schedule}
Throughout this appendix we ground $o$ (fixing $x_o=0$) and work on the connected graph of all physical edges seen so far. Each physical edge $ij$ contributes $(1-\gamma)(x_i-x_j)^2+\gamma(x_i^2+x_j^2)$ to the energy. In the first batch, Step~1 activates $s$ before Grow; in every later batch, $r=f-Mx$ is supported on $s$ and the seen neighborhood of $U$, so all sources and activations use seen labels and the seen graph remains connected. Physical edges discovered later never touch a previously activated row, so inserting them commutes with eliminating those rows, leaves prior transfers unchanged, and preserves spectral comparisons.

A \emph{rebuild} eliminates a set $I$ of rows from a grounded network $H$ by replacing $H$ on $\bar I$ with a sparse approximation to the Schur complement $H/I=H_{\bar I\bar I}-H_{\bar I I}H_{II}^{-1}H_{I\bar I}$, whose exact quadratic form minimizes $H$-energy over the eliminated coordinates.

Start a fresh schedule at the beginning of each segment $t$. Reserve a power of two positions, specifically the smallest power of two strictly greater than $2/\eps+1$. Place $U_t$ in position~$0$, use one position for each subsequent activation event in segment $t$ (grouping simultaneous crossings into one position), and leave the remaining positions empty. Because $\vol U\le2/\eps$ and every vertex has degree at least $1$, there are at most $2/\eps$ activation events, so the schedule never overflows and has tree depth $O(h)=O(\ell)$.

At the midpoint of every binary interval, immediately after finishing its left half:
\begin{quote}
Restore the network and rate vector from entry to the interval (initially the physical graph and $b$), retaining all physical edges discovered in the meantime. Let $I$ be the union of rows placed in the left half. Update the rate on ordinary coordinates by $a\gets\T_I^H a$, then eliminate $I$ to form a sparse approximate Schur complement for use in the right half.
\end{quote}
Skip empty blocks. Rollbacks never undo vertex activations or exterior counts. At any point in the segment, only the left siblings along the path from the current position to the root remain live: at most $O(\ell)$ rebuilds, each consisting of $O(\ell)$ elimination steps with relative spectral error $\zeta=\ell^{-4}$ per step.

\subsection{Lifting block errors to~\eqref{eq:rate}}
\begin{lemma}[Lifting]\label{lem:lift}
Assume every live elimination step has relative spectral error at most $\zeta=\ell^{-4}$ and every transfer linear system is solved to maximum error $\omega$. Then the live network and computed rate satisfy~\eqref{eq:rate}.
\end{lemma}
\begin{proof}
Complete the physical graph through the end of the batch for the analysis. Consider first a single elimination step with error $\Delta$ (output minus exact Schur complement of its input). Pad $\Delta$ by zeros on all rows eliminated up to and including this step. Adding the padded $\Delta$ \emph{before} elimination leaves the step's transfer unchanged (since $\Delta$ vanishes on the eliminated rows and columns) and produces the exact stored output; by energy minimization, the relative spectral bound still holds before elimination. Moving all step errors back to the start of the segment yields a symmetric perturbation with relative spectral error at most $(1+\zeta)^{O(\ell^2)}-1\le\xi$, so by minimization the trace of every live network stays $O(1/\eps)$.

A transfer uses the whole block $I$ \emph{before} its internal elimination steps. For each live rebuild, lift its total error (output minus the exact Schur complement of its input) onto the surviving rows, padding by zeros elsewhere. This leaves the rows and columns of $I$ intact, so the block transfer and harmonic extension are unchanged. The same bound $\xi$ holds, and all errors vanish on $U_t$, which lies in the first live block.

Evaluate each grounded form at $g_{\rm ord}-g_o\one$ to restore ground. Then $\tLa\one=0$, $-\xi\La\preceq E\preceq\xi\La$ and $E_{U_t,:}=0$. Nonnegativity follows from the block extensions. In each grounded network $H$ the extension $\Pj_{I,{\rm grounded}}^H$ is nonnegative with row sums at most one. Restoring $o$ assigns the remaining weight to $g_o$, making every extended value a convex combination of exterior values. Composing these extensions gives $\Pj_{U'}^{\tLa}\ge0$, and the exact transfers compose to $\T_{U'}^{\tLa}b$.

Numerically, for each block transfer we compute the potential to maximum error $\omega$, subtract $\omega\one$, clip below at zero, use the result to update the ordinary exterior rates, and zero the eliminated entries. This underestimates each exact potential by at most $2\omega$. Since exterior transfer coefficients are nonnegative and the trace is $O(1/\eps)$, each live block loses $O(\omega/\eps)$ ordinary mass. Mass contraction across the $O(\ell)$ live blocks keeps the total ordinary $\ell_1$ loss at $O(\ell\omega/\eps)$. Assigning all missing mass $B-\|\widehat r_{\rm ord}\|_1$ to $\widehat r_o$ restores $\|\widehat r\|_1=B$ and $\widehat r\ge0$, at most doubling the $\ell_1$ error to $O(\ell\omega/\eps)\le\nu=N^{-25}$. This proves~\eqref{eq:rate}.
\end{proof}

\subsection{Distances, prices, and one elimination step}
Recall $D_*=2^{\lfloor\log_2(1/\sqrt\gamma)\rfloor}$ and the capped seen-graph distance $\tau_e\le D_*$. Only physical edges enter the distance oracle, so rollbacks never delete edges from it. Because the seen graph is connected and has at most $\vol U\le2/\eps$ edges, it contains at most $1+\lfloor2/\eps\rfloor$ vertices. Capping the deterministic incremental distance estimates of~\cite[Theorem~1.1]{fng} on $1+\lfloor2/\eps\rfloor$ preallocated labels gives $\tau_e\le\widehat\tau_e\le\kappa\tau_e$ with polylogarithmic stretch $\kappa$, polylogarithmic query time, and $\soft(1/\eps)$ total update time. Within a rebuild, use the same deterministic estimate for every occurrence of a pair, computing it on demand.

Distances control potential differences in any physical energy $H$:
\begin{equation}\label{eq:path}
 (x_i-x_j)^2\lesssim \tau_{ij}\norm xH^2 .
\end{equation}
On a shortest path of length at most $D_*$, this follows from Cauchy--Schwarz. On a longer path, compare each endpoint to the average of the first $D_*$ vertices along the path: the squared difference from the average costs $O(D_*)\norm xH^2$ by Cauchy--Schwarz, and the squared average costs at most $1/(\gamma D_*)\cdot\norm xH^2=O(D_*)\norm xH^2$ by the physical ground weights $\gamma$. Energy minimization and spectral approximation preserve~\eqref{eq:path} up to constants.

\lead{One elimination step}
Given a grounded network $H$ and $n'$ rows still to eliminate in the current block, greedily assign them to four bins, placing each row in the bin minimizing its total weight $w_{ij}(1/H_{ii}+1/H_{jj})$ to earlier rows in that bin. By averaging, total within-bin weight is at most $n'/4$, so at least half of the rows have internal conductance at most $H_{ii}/2$. Let $I$ be the largest bin restricted to these good rows; then $|I|\ge n'/8$, so $O(\ell)$ steps empty the block.

Retain all records outside $I$. Add the ground increments $-H_{\bar I I}H_{II}^{-1}(H\one)_I$ using $120\ell$ terms of the Neumann series for the internal walk: since internal transition row sums are at most $1/2$ and the exact solution is at most $\one$, the omitted tail in the potential lies between $0$ and $N^{-120}\one$.

For the ordinary fill, use marked random walks~\cite{dggp} with sampling rate $\rho=\ell^{24}$. For each ordinary record $e$ touching $I$, run $n_e=\lceil\rho\kappa w_e\widehat\tau_e\rceil$ independent trials. In each trial, run two independent random walks from the endpoints of $e$ until leaving $I$, selecting at each interior vertex $i\in I$ an incident record (including ground) with probability equal to its weight divided by $H_{ii}$, and join the two walks through $e$ into a path $P$. Discard trials that hit ground or end at identical terminals. Otherwise, for the terminal pair $e'$, output a record of weight $1/(\rho\widehat\tau_{e'})$ with probability
\[
 \frac{\rho w_e\widehat\tau_e\widehat\tau_{e'}}{n_e\sum_{f'\in P}\widehat\tau_{f'}}\le1,
\]
which is a valid probability since $\widehat\tau_{e'}\le\kappa\sum_{f'\in P}\widehat\tau_{f'}$ by the triangle inequality and $n_e\ge\rho\kappa w_e\widehat\tau_e$. Each created record has birth price $\tau_{e'}/(\rho\widehat\tau_{e'})\in[1/(\rho\kappa),1/\rho]$.

\begin{lemma}[One elimination step]\label{lem:step}
Fix any history up to this step with $\vol U\le2/\eps$ and all earlier spectral bounds valid. The sampled ordinary fill is unbiased. Its expected price is at most the price $\Pi_{\rm in}$ of the removed ordinary records touching $I$. Except with probability $O(N)\exp(-\Omega(\rho\zeta^2))$, the sampled complement has relative spectral error at most $\zeta$ and the new ordinary fill costs at most $\Pi_{\rm in}+\zeta\max(1,\Pi_{\rm in})$.
\end{lemma}
\begin{proof}
In the exact Neumann expansion of $H/I$, each path $P$ with distinct exterior endpoints and nonempty interior in $I$ appears (up to reversal) with weight $w_P=(\prod_{f'\in P}w_{f'})/(\prod_{i\ {\rm interior}}H_{ii})$, counting repetitions. Fixing an orientation of each record $e$, marking one occurrence of $e$ in $P$ orients $P$ uniquely, and the two independent walks realize that marked path with probability $w_P/w_e$. Summing the expected output weight over all marks along $P$ gives $\sum_{e\in P}w_P\widehat\tau_e/(\sum_{f'\in P}\widehat\tau_{f'})=w_P$, proving unbiasedness. By the triangle inequality, the expected output price is $\sum_P w_P\tau_{e'}\le\sum_P w_P\sum_{e\in P}\tau_e\le\Pi_{\rm in}$ upon grouping marks by their marked input record.

Normalize each trial's rank-one Laplacian matrix by congruence with $(H/I)^{-1/2}$. By~\eqref{eq:path}, each normalized matrix is positive semidefinite of operator norm $O(1/\rho)$, and their expectations sum to at most the identity; squaring yields a variance parameter of $O(1/\rho)$. Matrix Bernstein~\cite[Theorem~6.1]{tropp} bounds the relative spectral error of the ordinary fill by $\zeta/2$ except with probability $O(N)\exp(-\Omega(\rho\zeta^2))$. By the trace bound $O(1/\eps)$ and retained physical ground weights $\ge\gamma$, ground truncation adds relative error at most $O(N^{-120}/(\eps\gamma))\le\zeta/2$. Finally, each output price lies in $[0,1/\rho]$ with total variance at most $\Pi_{\rm in}/\rho$, so scalar Bernstein gives the price bound with the same failure probability.
\end{proof}

\subsection{Local work and event scheduling: proof of \texorpdfstring{\cref{lem:time}}{Lemma 5.1}}
Store immutable adjacency lists by endpoint for physical edges and surviving new records of each live rebuild. Aggregate ground increments by vertex in each list. Gather only the block rows and discard records whose other endpoint is already eliminated. Let $n_0$ count these rows and all entries inspected, including old records. Let $\Pi_0$ be the current ordinary price incident to the block. By \cref{lem:step}, this price including replacements stays $O(1+\Pi_0)$ over the $O(\ell)$ steps. Old records are counted in $n_0$. Records created in this rebuild retain price at least $1/(\rho\kappa)$ because distances stay fixed. Thus summing $n_e$, with one rounding term per record, costs $O(n_0+\rho\kappa^2(1+\Pi_0))$ per step. Internal transition row sums are at most $1/2$, so each walk finishes in $O(\ell)$ steps with high probability. Prefix sums, binary search and balanced dictionaries give $\soft(n_0+1+\Pi_0)$ work for the rebuild, transfer solve and rollback.

A heap stores the next crossing time of each exterior vertex. At value $v_i<q_i$ its wait is $(q_i-v_i)/\widehat r_i$ (infinite for zero rate). Advance to the next crossing or segment end, activating all ties, including hits at the end. Before changing a rate, settle its elapsed count and then reschedule it. On rollback, an undo log identifies exactly the rates modified in the left half. Each heap operation is thus charged to a touched entry; boundary scans cost $\soft(1/\eps)$ across all $J=O(h)$ segments.

Each row is gathered at most once per level, so physical scans and ground lookups cost $\soft(1/\eps)$. Each old record contributes at most its birth price to $\Pi_0$ and costs at most $\rho\kappa$ times that price to inspect. This proves \cref{lem:time}.

\section{Charging old records at creation}\label[appendix]{app:price}
Fix a segment history satisfying the local spectral bounds. We bound $\Pi_{\rm read}$ deterministically in terms of one sampling error $\mathcal Q$, which vanishes for exact elimination. \Cref{app:adaptive} bounds this error for sampled elimination. Grow uses the seen graph. The full graph and later discoveries enter only the analysis.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Graph and time & Use \\
\midrule
$\tau_e$ & Seen graph at sampling & Sampling and birth price \\
$z_i=D_{Z_k}(i)$ & Fixed input graph, $Z_k$ known at node end & Identify possible reads \\
$H_k, H_k+E_k$ & Step outputs plus later edges through node end & Energy and dual norms \\
\bottomrule
\end{tabular}
\end{center}
\subsection{Which records can be read?}
A \emph{group} fixes a depth of the binary tree and an index within the midpoint rebuild. Take the corresponding step of each node at that depth, skipping missing steps, and number the steps $k$ in time order. There are $O(\ell^2)$ groups. Write $C,C'$ for the rows placed in the left and right halves of the node at step $k$. Among ordinary vertices, including those not yet seen, put
\[
 \begin{aligned}
  S_k&=\{\text{rows surviving just after the step}\},\\
  V_k&=S_k\cap(C\cup C'),\qquad Z_k=S_k\setminus V_k .
 \end{aligned}
\]
Thus $V_k$ includes the remaining rows of $C$ and all rows of $C'$. The next node starts with every earlier position eliminated. Even if rollback changes the sampled edges, it follows that
\begin{equation}\label{eq:nesting}
                         S_k\supseteq Z_k\supseteq S_{k+1}.
\end{equation}

\lead{Two distances}
For a new ordinary fill pair $e=ij$, let $\tau_e$ be its capped distance in the graph \emph{seen at sampling}. To locate endpoints that may trigger a read, we also use distance in the \emph{fixed input graph}:
\[
 D_A(x)=\min\{D_*,\dist_{\rm full}(x,A)\},\quad
 z_i=D_{Z_k}(i),\qquad z_e=\min\{\tau_e,z_i+z_j\}.
\]
Take $D_\varnothing=D_*$. Among survivors, $z_i>0$ exactly on $V_k$.

Index pairs separately at each step. Write $w_e$ for the conditional mean of the new weight on $e$ before the draws, $\widehat w_e$ for its realization and $\Omega_e=w_e+\widehat w_e$. By \cref{lem:step}, $w_e$ is the exact fill weight. A record read by a later rebuild must have survived its own rebuild and have an endpoint in $C'$. Thus $z_e\ge1$ at creation, even for a record later filtered out. Each endpoint is gathered at most once per later depth, so
\begin{equation}\label{eq:inspect}
        \Pi_{\rm read}\lesssim\ell\sum_{\rm groups}\ \sum_{e\ {\rm in\ group}}\Omega_e\tau_e z_e .
\end{equation}
For counting alone, the indicator $z_e>0$ would suffice. The factor $z_e$ also lets the same sum control sampling error in \cref{app:adaptive}.

\lead{A distance that doubles}
Fix a dyadic scale $1\le R\le D_*$. On the surviving rows we want a function equal to $\min(R,z_i)$. Extending these values by the distance to $Z_k$ everywhere could charge the same eliminated region at many steps. Instead, on the entire input graph set
\begin{equation}\label{eq:double}
       a_k(x)=\min\{R,(D_{Z_k}(x)-2D_{S_k}(x))_+\},\qquad a_k(o)=0 .
\end{equation}
On $S_k$ the subtracted term is zero. At any fixed vertex $x$, \eqref{eq:nesting} gives $D_{S_k}(x)\le D_{Z_k}(x)\le D_{S_{k+1}}(x)$. The first positive charge raises this distance to at least one, and each subsequent charge more than doubles it. Hence $a_k(x)>0$ for at most $1+\log_2 D_*$ steps of the group.

Write $H_k$ and $H_k+E_k$ for the exact and sampled outputs of step $k$ on its actual input. For analysis, add to both the physical edges discovered after that step through the end of its node. These edges miss the eliminated rows. Restrict functions to the vertices of the form being evaluated. Let $H_k^\circ$ denote either output.

\begin{lemma}[Cost of the distance functions]\label{lem:double}
For any functions $0\le g_k\le R$ on the respective node-end graphs, zero at ground and $1$-Lipschitz on physical edges,
\begin{equation}\label{eq:double-energy}
      \sum_k\left(\norm{a_k}{H_k^\circ}^2+\norm{a_k g_k/R}{H_k^\circ}^2\right)
         \lesssim \ell/\eps .
\end{equation}
\end{lemma}
\begin{proof}
Use~\eqref{eq:double} also on the eliminated rows. On physical edges $a_k$ is $3$-Lipschitz and $a_kg_k/R$ is $4$-Lipschitz. Each function costs $O(1)$ energy per edge, including ground contributions since $\gamma R^2\le1$. An edge pays only when some endpoint has $a_k>0$, hence $O(\ell)$ times. The final seen graph has at most $2/\eps$ edges. Minimizing over eliminated rows and using the spectral comparison of \cref{lem:lift} proves the bound.
\end{proof}

\subsection{How much energy does elimination release?}
A test level assigns a voltage $g_J$ to each interval $J$ at one depth. Call the family \emph{admissible} if the voltages vanish at ground, take values in $[0,D_*]$, change by at most one per physical edge on their respective end graphs, and have total support volume at most $\Lambda=C_2\ell^2/\eps$ for a sufficiently large constant $C_2$. Use seen degrees at each interval end. Total physical energy is $O(\Lambda)$ since $\gamma D_*^2\le1$.

For now take a test level no deeper than the group. Each node of the group lies inside one $J$; use $g=g_J$ throughout that node. For a grounded form $H$ and rows $V$, completing the square gives
\[
 |u|_{H,V}=\sup_{\supp y\subseteq V,\,\norm yH\le1}y^\top u,\qquad
 \Drop_V(H,g)=|Hg|_{H,V}^2=\norm gH^2-\norm{\Pj_V^H g}H^2 .
\]
Thus $\Drop_V$ is the energy released by minimizing over $V$. To measure how much a sampling step can perturb this release, define
\begin{equation}\label{eq:q-def}
         \mathcal Q=\sup\left(\sum_k |E_k g_J|_{H_k,V_k}^2\right)^{1/2}
\end{equation}
over groups, such test levels and admissible families. Only the rows in $V_k$ enter the dual norm. The test $g_J$ itself may be nonzero outside $V_k$.

\begin{lemma}[Released energy]\label{lem:X}
For either choice of outputs and every such family,
\begin{equation}\label{eq:release-direct}
 \left(\sum_k\Drop_{V_k}(H_k^\circ,g_J)\right)^{1/2}
                \lesssim\sqrt\Lambda+\ell^2\mathcal Q .
\end{equation}
\end{lemma}
\begin{proof}
At a node let $H_0$ be the entry form completed through the node end, $W=C\cup C'$ and $d_H(V)=\sqrt{\Drop_V(H,g)}$. With exact elimination the child releases add to the parent release:
\[
     d_{H_0}(C)^2+d_{H_0/C}(C')^2=d_{H_0}(W)^2 .
\]
Successive minimizations equal joint minimization. Completing $H_0$ does not change the left release, since later physical edges miss $C$.

For a sampled rebuild, pad each step error by zeros on all rows eliminated through that step and let $\bar E$ be their sum. By the lifting argument of \cref{lem:lift}, $H'=H_0+\bar E$ has relative error $\beta=O(\ell\zeta)$ and $H'/C$ is the right child's completed entry form. Put $\eta_0=|\bar E g|_{H_0,W}$. The dual triangle inequality gives, for $V=C,W$,
\[
 \frac{(d_{H_0}(V)-\eta_0)_+}{\sqrt{1+\beta}}\le d_{H'}(V)
 \le\frac{d_{H_0}(V)+\eta_0}{\sqrt{1-\beta}} .
\]
Only the right child uses the sampled rebuild. Since $a^2-(a-b)_+^2\le2ab$ for $a,b\ge0$ and $d_{H_0}(C)\le d_{H_0}(W)$, the lower bound gives
\[
 d_{H_0}(C)^2-d_{H'}(C)^2
 \le \beta d_{H_0}(W)^2+2\eta_0 d_{H_0}(W).
\]
Adding the upper bound on $d_{H'}(W)^2$ now bounds the two child releases:
\[
 d_{H_0}(C)^2+d_{H'/C}(C')^2
 =d_{H_0}(C)^2+d_{H'}(W)^2-d_{H'}(C)^2
 \le\big((1+O(\beta))d_{H_0}(W)+O(\eta_0)\big)^2 .
\]
For an intermediate output, lift only the prefix through that step, omitting its last error for the exact output. Minimizing first over the eliminated rows leaves at most $d_{H'}(W)^2$ to release on $V_k$, with $H'$ now the prefix lift.

A unit-energy vector on $W$ in $H_0$ restricts after each step to a vector supported on $V_k$ with $H_k$-energy at most two by minimization and spectral comparison. Thus $\eta_0\le2\sum_{\rm steps}|E_k g|_{H_k,V_k}$. Across a depth, each step index forms one group, so the Euclidean norm of the $\eta_0$'s is $O(\ell\mathcal Q)$ by~\eqref{eq:q-def}.

Let $\mathcal R_j$ be the Euclidean norm of the entry values $d_{H_0}(W)$ at depth $j$ below the test level. Taking norms in the child bound gives
\[
 \mathcal R_0\lesssim\sqrt\Lambda,\qquad
 \mathcal R_{j+1}\le(1+O(\ell\zeta))\mathcal R_j+O(\ell\mathcal Q).
\]
The first bound follows by comparison to the physical energy of the tests. Over $O(\ell)$ depths, the factors multiply to $O(1)$ since $\zeta=\ell^{-4}$. Applying the same estimate to the final prefix proves~\eqref{eq:release-direct}.
\end{proof}

\subsection{From energy to birth prices}
We now combine the two energy bounds. Fix an admissible family as above with $g_J\le R$. Suppress $k$ and write $a=a_k$, $g=g_J$. Expanding each edge, including links to ground, gives
\[
 \sum_{ij\in H_k^\circ}w_{ij}\frac{a_i+a_j}{R}(g_i-g_j)^2
       =2(ag/R)^\top H_k^\circ g-2a^\top H_k^\circ(g^2/(2R)).
\]
On surviving vertices, both $ag/R$ and $a$ are supported on $V_k$. Thus each pairing is bounded by the energy norm of its first vector times the square root of the release for its second vector. Both $g$ and $g^2/(2R)$ are admissible. Summing and applying Cauchy--Schwarz with \cref{lem:double,lem:X} gives
\begin{equation}\label{eq:localized}
 \sum_k\sum_{ij\in H_k^\circ}w_{ij}\frac{a_i+a_j}{R}(g_i-g_j)^2
        \lesssim\sqrt{\ell/\eps}\,(\sqrt\Lambda+\ell^2\mathcal Q).
\end{equation}

\lead{Separating endpoints before a shortcut appears}
To pay for a pair born at distance about $R$, we want a voltage difference of order $R$ up to logarithms. A test on the final graph alone may fail: an edge discovered later can make the endpoints neighbors. We use a test at every level, with auxiliary randomness drawn after fixing the history.

\begin{lemma}[Distance tests]\label{lem:disttest}
Fix a dyadic $1\le R\le D_*$. There are random admissible families, one per level and bounded by $R$, with the following property. If $i$ and $j$ are at seen distance at least $R$ at position $t$, then
\begin{equation}\label{eq:disttest}
       \sum_{J\ni t}\E\big(g_J(i)-g_J(j)\big)^2\gtrsim R^2/\ell^3 .
\end{equation}
\end{lemma}
\begin{proof}
Give each vertex an independent exponential $X_v$ of mean $\mu=R/(100\ell)$ and an independent fair mark. At position $t$, use seen distances to define
\[
       \psi_t(x)=\max_{v\ {\rm seen,\,marked}}
          \big(\min(X_v,R/4)-\dist_t(v,x)\big)_+
\]
with zero for an empty maximum. The function is nondecreasing in time and $1$-Lipschitz.

First ignore marks and caps. The winning score $X_v-\dist_t(v,x)$ beats all competitors and zero by at least $\mu/4$ with probability $e^{-1/4}$: condition on each candidate's competitors, use memorylessness given that it wins, and sum. Both endpoints have this gap and no cap binds with probability at least $2e^{-1/4}-1-O(1/\eps)e^{-25\ell}$. The winners must be distinct since their distances to their respective endpoints are at most $R/4$. With conditional probability $1/4$ the higher winner is marked and the other is not. Thus $|\psi_t(i)-\psi_t(j)|\ge\mu/4$ with constant probability.

Let $\psi_J$ denote the value at interval end. On that end graph take
\[
 \Delta_J=\psi_{\rm parent}-\psi_J,\qquad
 \Delta_{\rm root}=\psi_{\rm root},\qquad
 g_J=\tfrac12(\Delta_J-\mu/(100\ell))_+ ,
\]
with zero at ground. Each test is $1$-Lipschitz and bounded by $R$. At a fixed level, nonroot increments can be nonzero only for left children and cover disjoint time spans. Their sum at any vertex is at most $R/4$, so at most $O(\ell^2)$ tests there are nonzero. Charging final seen degrees gives total support volume at most $\Lambda$.

On the chain to position $t$, $\psi_t$ equals the root value minus all nonroot increments. Replacing $\Delta_J$ by $2g_J$ loses at most $\mu/100$ per vertex since the chain has at most $\ell$ nodes. On the separation event, $\sum_{J\ni t}|g_J(i)-g_J(j)|\ge\mu/16$. Cauchy--Schwarz proves~\eqref{eq:disttest}.
\end{proof}

\lead{Summing over scales}
For $R\le\tau_e<2R$ we have $z_e\le2(a_i+a_j)$. At the last position $t$ of the left half, \cref{lem:disttest} gives
\[
 \tau_e z_e\lesssim\ell^3\sum_{J\ni t}\E\left[\frac{a_i+a_j}{R}
                         (g_J(i)-g_J(j))^2\right].
\]
Multiply by $\Omega_e$ and sum over the group. The mean and realized fill weights occur respectively in $H_k$ and $H_k+E_k$, so at each test level no deeper than the group we use~\eqref{eq:localized} twice. At a finer level each $J$ contains at most one group midpoint. Bound $(a_i+a_j)/R$ by two and compare each output at sampling, before completion, to the physical energy of $g_J$ at the end of $J$. This costs $O(\Lambda)$ across the level: the physical graph at sampling is a subgraph of that end graph.

Summing over $O(\ell)$ levels and $O(\ell)$ scales and using $\ell/\eps\le\Lambda$ gives, for every group,
\begin{equation}\label{eq:fresh}
             \sum_e\Omega_e\tau_e z_e
               \lesssim \ell^5(\Lambda+\ell^2\sqrt\Lambda\,\mathcal Q).
\end{equation}
Substitution in~\eqref{eq:inspect} over $O(\ell^2)$ groups yields
\begin{equation}\label{eq:read-sum}
       \Pi_{\rm read}\lesssim \ell^8(\Lambda+\ell^2\sqrt\Lambda\,\mathcal Q).
\end{equation}

\clearpage
\section{Sampling under adaptive activations}\label[appendix]{app:adaptive}
To bound $\mathcal Q$ in~\eqref{eq:read-sum}, we must allow both the test family and the rows $V_k$ to depend on the samples. We first prove a tail bound for any rule using only the past, then cover all tests by a finite set of such rules.

\subsection{What must be predicted?}
Fix a group and a test level no deeper than the group. Write $\partial_e g=g_i-g_j$ on $e=ij$. For coefficients $\vartheta_e$ on the possible new pairs in each step, set
\[
 \cL(\vartheta)=\sum_e(\widehat w_e-w_e)\vartheta_e,\qquad
 \cV(\vartheta)=\rho^{-1}\sum_e\Omega_e \vartheta_e^2/\tau_e.
\]
By duality the norm in~\eqref{eq:q-def} is the supremum of $\sum_k y_k^\top E_k g_J$ over $y_k$ supported on $V_k$ with $\sum_k\norm{y_k}{H_k}^2\le1$. Apart from the ground truncation, the sum equals $\cL(\vartheta)$ for
\[
 \vartheta_e=\partial_e g_J\,\partial_e y_k,\qquad
 |\partial_e g_J|\le\tau_e,\qquad \sum_e\Omega_e(\partial_e y_k)^2\lesssim1.
\]
Use the physical path present at sampling for the first bound and spectral comparison for the second. Extend $y_k$ by zero on $Z_k$ and harmonically on eliminated rows in the fixed graph. Only eliminated rows and $V_k$ can be nonzero, all activated by node end. Thus at most $\lfloor2/\eps\rfloor$ entries are nonzero. Edges still unseen at node end miss these rows, so minimization and \cref{lem:lift} give total physical energy $O(1)$.

\lead{A predictable tail bound}
The target $\vartheta$ may depend on future draws. For any rule specifying $\Delta\vartheta$ from the fixed input and the past before each step's draws, and any fixed $\theta\in\mathbb R$,
\begin{equation}\label{eq:tail}
                 \E\exp\{\theta\cL(\Delta\vartheta)-\theta^2\cV(\Delta\vartheta)\}\le1.
\end{equation}
In a marked trial of weight $w$, put $X=w(\Delta\vartheta)_e$ and $Y=w(\Delta\vartheta)_e^2/(\rho\tau_e)$, both zero on discard. Then $X^2\le Y$ since $w\le1/(\rho\tau_e)$. Write $\E_-$ for expectation given the past. Using $e^{u-u^2}\le1+u+u^2$,
\[
  \E_- e^{\theta X-\theta^2Y}\le 1+\theta\E_-X+\theta^2\E_-Y
                 \le e^{\theta\E_-X+\theta^2\E_-Y}.
\]
Divide by the last term and iterate: $X-\E_-X$ and $Y+\E_-Y$ sum to $\cL(\Delta\vartheta)$ and $\cV(\Delta\vartheta)$. Complete the draws of a failing step and pad by zeros after stopping. We never condition on success.

\subsection{A short description of the tests}
\begin{lemma}[Predicting differences]\label{lem:encode}
For each dyadic $1\le T\le N^{60}$ there are $\exp(O(T\ell))$ predictable rules. For every history satisfying the local spectral bounds, every admissible family and every choice of dual vectors above, one rule gives
\begin{equation}\label{eq:code}
 |\widehat{\partial_e g}|\le\tau_e,\qquad
 |\partial_e g-\widehat{\partial_e g}|^2\lesssim\Lambda\tau_e/T,\qquad
 |\partial_e y_k-\widehat{\partial_e y_k}|^2\lesssim z_e/T .
\end{equation}
\end{lemma}
\begin{proof}
Encode a list of corrections (step, voltage, pair, sign). The list may depend on the run; replay of a fixed list uses only the past.

\lead{One correction}
Represent a voltage $\chi$ by the vector $v=\mathcal B\chi$ with three coordinates
$\sqrt{1-\gamma}(\chi_i-\chi_j),\sqrt\gamma \chi_i,\sqrt\gamma \chi_j$ per physical edge. Its squared norm is the physical energy. On the current graph put
\[
 r(i,j)=\sqrt{\min(D_*,\dist(i,j))},\qquad
 b_{ij}=\mathcal B(\mathcal B^\top\mathcal B)^{-1}(\mathbf e_i-\mathbf e_j).
\]
Then $\langle b_{ij},v\rangle=\chi_i-\chi_j$ and $\|b_{ij}\|^2\le c_0r(i,j)^2$ by~\eqref{eq:path}. Initialize a separate predictor $w=0$ for each voltage $\chi$. Predict differences using $\widetilde\chi=(\mathcal B^\top\mathcal B)^{-1}\mathcal B^\top w$, so $\widetilde\chi_i-\widetilde\chi_j=\langle b_{ij},w\rangle$.

Before each step, while a required pair has absolute error above $\eta r(i,j)$, record its indices and sign and set
\[
 w\gets w+\operatorname{sgn}\langle b_{ij},v-w\rangle
                          \frac{\eta b_{ij}}{c_0 r(i,j)} .
\]
On a growing graph, pad $b_{ij}$ and $w$ by zeros on future edges. Each update reduces $\|v_{\rm end}-w\|^2$ by at least $2\eta^2/c_0-\eta^2/c_0=\eta^2/c_0$. Thus $O(\|v_{\rm end}\|^2/\eta^2)$ updates suffice across all snapshots.

\lead{Which pairs to use}
For each $g_J$, keep its own predictor on the growing seen graph, appending zeros as edges arrive. Use all seen pairs with $\eta=\sqrt{\Lambda/T}$ and clip predictions to $[-\tau_e,\tau_e]$. For each $y_k$, start two predictors at zero on the fixed input graph, one for the positive part and one for the negative part. Use $\eta=1/\sqrt T$ and all pairs in $\mathcal N$, the seen vertices together with their lists of $\lfloor2/\eps\rfloor+1$ nearest vertices (all if fewer, ties fixed). The full graph and lists are fixed before the draws and used only in the proof.

Splitting signs cannot increase total energy. The budgets $O(\Lambda)$ and $O(1)$ thus allow $O(T)$ corrections. Schedule positions, discovery indices and list ranks cost $O(\ell)$ bits per correction, independent of graph size. Before each step's draws, replay the recorded signs to predict all candidate pairs. Replay never uses the target. Ignore invalid instructions as encountered, leaving past predictions unchanged.

\lead{Recovering zeros without knowing the future rows}
For a dual part $\chi\ge0$, we need the error to scale with $\sqrt{z_e}$, not just $\sqrt{\tau_e}$. On $\mathcal N$ set
\[
                   \widehat\chi_i=\widetilde\chi_i-\min_{j\in \mathcal N}\{\widetilde\chi_j+\eta r(i,j)\}.
\]
Taking $j=i$ gives $\widehat\chi_i\ge0$. For every $j\in\mathcal N$, the pair error gives
\[
 \widetilde\chi_i-\widetilde\chi_j-\eta r(i,j)\le \chi_i-\chi_j\le\chi_i,
\]
since $\chi_j\ge0$. Maximizing over $j$ gives $\widehat\chi_i\le\chi_i$, so the error vanishes at every zero of $\chi$. Truncation and square root preserve the triangle inequality. In this metric $r$, both $\chi-\widetilde\chi$ and the minimum are $\eta$-Lipschitz, so $\chi-\widehat\chi$ is $2\eta$-Lipschitz.

If $z_i+z_j<\tau_e\le D_*$, then $Z_k\ne\varnothing$ and neither distance is capped. For each endpoint $i$, a nearest vertex of $Z_k$ is a zero. If it is missing from the list for $i$, the list contains $\lfloor2/\eps\rfloor+1$ vertices no farther away. At most $\lfloor2/\eps\rfloor$ can be nonzero, so one is a zero within distance $z_i$. Comparing each endpoint to such a zero bounds the difference error by $2\eta(\sqrt{z_i}+\sqrt{z_j})$. Otherwise compare the endpoints directly, using $r(i,j)\le\sqrt{\tau_e}$. Subtracting the two predictions proves~\eqref{eq:code}.
\end{proof}

\subsection{Summing the errors over precision levels}
\begin{proof}[Proof of \cref{lem:reads}]
Let $\vartheta^T$ be the product of the two predicted differences at precision $T$ and put $\vartheta^{1/2}=0$. For each consecutive pair of rules write $\Delta\vartheta=\vartheta^T-\vartheta^{T/2}$. Apply~\eqref{eq:tail} with both signs of the fixed parameter
$\theta=T\sqrt\rho/(\ell^2\sqrt\Lambda)$. By Markov's inequality and a union bound, except with probability $N^{-4}$,
\begin{equation}\label{eq:fixed-tail}
                  |\cL(\Delta\vartheta)|\lesssim T\ell/\theta+\theta\cV(\Delta\vartheta)
\end{equation}
simultaneously for all choices. For each fixed pair of lists the coefficients are predictable, and a threshold $aT\ell$ in the exponent gives a two-sided tail at most $2e^{-aT\ell}$. There are $\exp(O(T\ell))$ pairs including groups and levels. A large enough implicit constant in~\eqref{eq:fixed-tail} thus gives total failure at most $N^{-6T}$ at scale $T$.

Fix a history satisfying both~\eqref{eq:fixed-tail} and the local spectral bounds. Only now choose accurate rules from \cref{lem:encode}. Expand the product error as
\[
 \vartheta_e-\vartheta_e^T=(\partial_eg-\widehat{\partial_eg})\partial_e y_k+
                \widehat{\partial_eg}(\partial_e y_k-\widehat{\partial_e y_k}).
\]
By~\eqref{eq:code} and the same sum that paid for old reads in~\eqref{eq:fresh},
\[
 \rho\cV(\vartheta-\vartheta^T)
 \lesssim T^{-1}\Big(\Lambda\sum_e\Omega_e(\partial_e y_k)^2+\sum_e\Omega_e\tau_e z_e\Big)
 \lesssim \frac{\ell^5}{T}(\Lambda+\ell^2\sqrt\Lambda\,\mathcal Q).
\]
Apply the triangle inequality for $\sqrt{\cV}$ at $T$ and $T/2$ to get the same bound up to constants for $\Delta\vartheta$. At $T=1$ the coarser prediction is zero, so use $|\partial_e g|\le\tau_e$ to get
\[
 \rho\cV(\vartheta)\le\sum_e\Omega_e\tau_e(\partial_e y_k)^2\lesssim D_*\le4/\eps\le\Lambda .
\]
The two bounds in~\eqref{eq:fixed-tail} are now independent of $T$:
\[
 \frac{T\ell}{\theta}=\frac{\ell^3\sqrt\Lambda}{\sqrt\rho},
 \qquad
 \theta\cV(\Delta\vartheta)\lesssim\frac{\ell^3}{\sqrt\rho}
                  (\sqrt\Lambda+\ell^2\mathcal Q).
\]

At $T=N^{60}$, the trace and step bounds give $\sum_e\Omega_e\tau_e,\sum_e\Omega_e\tau_e z_e\le N^4$. By Cauchy--Schwarz and the first variance bound above, the squared remainder is at most $\rho\cV(\vartheta-\vartheta^T)\sum_e\Omega_e\tau_e\le N^{-50}$. Ground truncation costs at most $N^{-5}$ in norm by the $O(N^{-120}/\eps)$ diagonal error, test bound $D_*$ and inverse norm $O(1/\gamma)$.

Summing the $O(\ell)$ increments and taking the supremum gives
\[
       \mathcal Q\lesssim\frac{\ell^4}{\sqrt\rho}
                  (\sqrt\Lambda+\ell^2\mathcal Q)+N^{-5}.
\]
Since $\rho=\ell^{24}$, absorb the $O(\ell^{-6})\mathcal Q$ term to obtain $\mathcal Q=O(\ell^{-8}\sqrt\Lambda)$. By~\eqref{eq:read-sum}, $\Pi_{\rm read}=O(\ell^8\Lambda)=O(\ell^{10}/\eps)$. Thus for the fixed activation rule and some absolute $C$,
\[
 \Pr\{\text{all local spectral bounds hold and }\Pi_{\rm read}>C\ell^{10}/\eps\}
       \le \sum_{T\ {\rm dyadic}}N^{-6T}\le N^{-4}.
\]
The exceptional event may depend on the rule. We did not condition the draws on spectral success.
\end{proof}

\subsection{Failure probability for Grow}\label{app:prob}
Omit the work cutoff. Until the first failure, \cref{sec:alg} rules out volume overflow even at the next activation. Trace $O(1/\eps)$ and minimum sampled edge weight $1/(\rho\kappa D_*)$ bound the numbers of records, trials, steps and solves by a polynomial in $1/\eps,\ell$, less than $N=2^{C_0h}$ for large $C_0$.

Allow failure $N^{-6}$ per SDD solve and cap walk lengths at a large multiple of $\ell$. Couple to uncapped walks until the first timeout. Fix the history before a segment. Its activation rule uses only past draws, so \cref{lem:reads} bounds the probability that the spectral bounds hold but the read bound fails by $N^{-4}$. Average over this history and sum over the $J$ segments. Combining this with the solve guarantees, the conditional bounds of \cref{lem:step} and geometric walk tails gives failure probability $O(N^{-3})$ per batch. Choosing $C_0$ large enough bounds total failure over all $O(h)$ batches and correction solves by $(\eps/2)^{c+3}$. On success \cref{sec:roadmap} gives $\soft(1/\eps)$ work, so the cutoff preserves the guarantee.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{references}

@inproceedings{acl,
  author    = {Andersen, Reid and Chung, Fan and Lang, Kevin},
  title     = {Local Graph Partitioning using {PageRank} Vectors},
  booktitle = {47th Annual IEEE Symposium on Foundations of Computer Science (FOCS)},
  year      = {2006},
  pages     = {475--486},
  publisher = {IEEE},
  doi     = {10.1109/FOCS.2006.44},
  note    = {\href{https://doi.org/10.1109/FOCS.2006.44}{doi:10.1109/FOCS.2006.44}}
}

@inproceedings{dggp,
  author    = {Durfee, David and Gao, Yu and Goranci, Gramoz and Peng, Richard},
  title     = {Fully dynamic spectral vertex sparsifiers and applications},
  booktitle = {Proceedings of the 51st Annual ACM SIGACT Symposium on Theory of Computing},
  year      = {2019},
  pages     = {914--925},
  publisher = {ACM},
  doi     = {10.1145/3313276.3316379},
  note    = {\href{https://doi.org/10.1145/3313276.3316379}{doi:10.1145/3313276.3316379}}
}

@inproceedings{fng,
  author    = {Forster, Sebastian and Nazari, Yasamin and {Probst Gutenberg}, Maximilian},
  title     = {Deterministic Incremental {APSP} with Polylogarithmic Update Time and Stretch},
  booktitle = {Proceedings of the 55th Annual ACM Symposium on Theory of Computing},
  year      = {2023},
  pages     = {1173--1186},
  publisher = {ACM},
  doi     = {10.1145/3564246.3585213},
  note    = {\href{https://doi.org/10.1145/3564246.3585213}{doi:10.1145/3564246.3585213}}
}

@article{tropp,
  author  = {Tropp, Joel A.},
  title   = {User-Friendly Tail Bounds for Sums of Random Matrices},
  journal = {Foundations of Computational Mathematics},
  year    = {2012},
  volume  = {12},
  number  = {4},
  pages   = {389--434},
  doi     = {10.1007/s10208-011-9099-z},
  note    = {\href{https://doi.org/10.1007/s10208-011-9099-z}{doi:10.1007/s10208-011-9099-z}}
}

@article{st,
  author  = {Spielman, Daniel A. and Teng, Shang-Hua},
  title   = {Nearly Linear Time Algorithms for Preconditioning and Solving Symmetric, Diagonally Dominant Linear Systems},
  journal = {SIAM Journal on Matrix Analysis and Applications},
  year    = {2014},
  volume  = {35},
  number  = {3},
  pages   = {835--885},
  doi     = {10.1137/090771430},
  note    = {\href{https://doi.org/10.1137/090771430}{doi:10.1137/090771430}}
}

@article{js,
  author  = {Jambulapati, Arun and Sidford, Aaron},
  title   = {Ultrasparse Ultrasparsifiers and Faster {Laplacian} System Solvers},
  journal = {ACM Transactions on Algorithms},
  year    = {2025},
  volume  = {21},
  number  = {3},
  pages   = {31:1--31:49},
  doi     = {10.1145/3593809},
  note    = {\href{https://doi.org/10.1145/3593809}{doi:10.1145/3593809}}
}

@misc{wy,
  author        = {Zhewei Wei and Mingji Yang},
  title         = {A Simple Active-Set Method for {PageRank}-Based Local Graph Clustering},
  year          = {2026},
  eprint        = {2608.16339},
  archiveprefix = {arXiv},
  url           = {https://arxiv.org/abs/2608.16339},
  note          = {\href{https://arxiv.org/abs/2608.16339}{arXiv:2608.16339}}
}

@misc{cwy,
  author        = {Guanyu Cui and Zhewei Wei and Mingji Yang},
  title         = {Accelerating the Local Push Primitive for {PageRank} Computation},
  year          = {2026},
  eprint        = {2609.12076},
  archiveprefix = {arXiv},
  url           = {https://arxiv.org/abs/2609.12076},
  note          = {\href{https://arxiv.org/abs/2609.12076}{arXiv:2609.12076}}
}

@misc{li,
  author        = {Rong-Hua Li and Quanqing Xu and Yichun Yang and Junjie Zhou},
  title         = {Nearly optimal Personalized {PageRank} computation},
  year          = {2026},
  eprint        = {2610.06959v2},
  archiveprefix = {arXiv},
  url           = {https://arxiv.org/abs/2610.06959v2},
  note          = {\href{https://arxiv.org/abs/2610.06959v2}{arXiv:2610.06959v2}}
}

@misc{zhou,
  author        = {Baojian Zhou},
  title         = {Accelerated Local Algorithms for Personalized and Regularized {PageRank}},
  year          = {2026},
  eprint        = {2609.14918},
  archiveprefix = {arXiv},
  url           = {https://arxiv.org/abs/2609.14918},
  note          = {\href{https://arxiv.org/abs/2609.14918}{arXiv:2609.14918}}
}
\end{document}